%% file: c115_manuscript.tex
\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\hypersetup{pdftitle={Memory removal in catalytic Bell experiments: uniform low-dimensional bounds and protected-sector readout},pdfauthor={Mark Gladden},pdfsubject={C115 / DOT-ABPH51-004-C112-01}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\osc}{osc}
\newcommand{\C}{\mathbb C}

\newcommand{\id}{\mathrm{id}}
\newcommand{\ket}[1]{\lvert#1\rangle}
\newcommand{\bra}[1]{\langle#1\rvert}
\newcommand{\proj}[1]{\ket{#1}\!\bra{#1}}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\T}{\mathcal T}
\newcommand{\D}{D}
\newcommand{\SEP}{\mathrm{SEP}}
\newcommand{\EB}{\mathrm{EB}}
\newcommand{\CP}{\mathrm{CP}}
\newcommand{\Kspace}{\mathfrak K}
\newcommand{\Dspace}{\mathfrak D}
\newcommand{\Cblk}{C_{\mathrm{blk}}}
\newcommand{\deph}{\mathcal D}
\newcommand{\source}{\rho_p}
\title{Memory removal in catalytic Bell experiments:\\uniform low-dimensional bounds and protected-sector readout}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{7 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
When can a memory that is nearly returned after a Bell experiment be replaced by additional copies of the source? For $\rho_p=(1-p)\proj{00}+p\proj{\psi^+}$, with $\ket{\psi^+}=(\ket{01}+\ket{10})/\sqrt2$ and fixed $0<p<1$, we prove a uniform approximation whenever one party's entire persistent memory has dimension at most three. For each tolerance $\eta>0$, finitely many source copies reproduce the same question and answer alphabets with averaged total-variation error at most $\eta+L\delta$, using at most $L+1$ copies. Here $\delta$ is the averaged trace-distance return error, and $L$ depends only on $p$, $\eta$, and the restricted party's number of outcomes. It is independent of the opposite finite memory dimension, the joint memory state, and the instruments. For $p\le2/3$, this excludes a fixed positive CHSH advantage with vanishing return error in this memory class. The proof uses source-dependent completely positive subchannels, separable preparations, and compression of surviving qutrit mass. A second result, under exact preservation of specified matched code sectors, bounds the original-record distance from a one-copy comparator by half the lost block coherence. The uniform copy bounds are qualitative; the sector bound has an explicit sharp half-loss coefficient.
\end{abstract}
\vspace{0.6em}
\begin{center}\footnotesize Memory removal concerns the recorded behavior. All persistent registers count toward the local dimension.\end{center}
\vspace{0.6em}]

\input{sections/01_introduction_model}
\input{sections/02_uniform_theorem}
\input{sections/03_source_reset}
\input{sections/04_survivor_compression}
\input{sections/05_protected_sectors}
\input{sections/06_scope_verification}

\clearpage\onecolumn
\appendix
\input{sections/appendix_uniform_cover}
\input{sections/appendix_supporting_results}
\input{sections/appendix_verification}

\clearpage
\bibliographystyle{unsrtnat}
\bibliography{references}
\end{document}

%% file: sections/01_introduction_model.tex
\section{Introduction}\label{sec:introduction}
A bipartite memory may assist a Bell experiment even if only its final marginal state is required to be returned. The memory can remain correlated with the recorded outcomes, and its averaged return does not imply return in every branch. The relevant question is therefore operational: can the observed behavior be generated using the source alone, with the same external questions and answers?

Bavaresco, Brunner, Girardin, Lipka-Bartosik, and Sekatski established that finite-copy activation of Bell nonlocality can be converted into catalytic activation~\cite{bavaresco2025}. Their instrument formulation distinguishes return conditioned on outcomes, return for each setting, and return averaged over settings, and treats consumed shared randomness separately. We study a restricted converse with stability under small return error: can a given catalytic behavior be approximated by a finite-copy experiment in the same Bell scenario? Our averaged-return model is analogous to their case (c3), with a possibly correlated question law and an explicit consumed shared coin.

The size restriction matters for approximate return. Embezzling families allow local operations to extract entanglement while disturbing an increasingly large catalyst arbitrarily little~\cite{vandam2003}. Here one party's entire persistent memory remains a qubit or qutrit even as the other party's finite memory grows. The issue is therefore uniformity under this asymmetric dimension constraint, while preserving the measured Bell behavior.

The principal result fixes the source family in Eq.~\eqref{eq:source} and bounds the \emph{entire} persistent memory on one side by a qubit or qutrit. The opposite memory may have any finite dimension, and the initial joint memory may be mixed or singular. A uniform finite-copy approximation follows. The construction retains the original final records and is deterministic in the operational sense that every run produces an answer. Its positive-map decomposition is used to specify a mixture of free initial preparations, rather than an observed success event.

The channel ingredients have substantial precedents. Entanglement-breaking channels admit measure-and-prepare representations~\cite{hsr2003}. Lami and Giovannetti characterize asymptotic preservation of entanglement~\cite{lami2016}; the peripheral structure of Wolf and P\'erez-Garc\'ia identifies protected quantum factors~\cite{wolf2010}. Quantum minorization and renewal methods provide relevant frameworks~\cite{george2026,vacchini2019}. Here these ingredients are joined to a subchannel selected from the actual source--memory dilation. Compactness is used only on the bounded party's instrument space, which is what permits uniformity in the opposite memory dimension.

The qutrit argument must accommodate a protected qubit on which a rank-one reset never occurs. Averaging the surviving mass before normalization and compressing it by a trace-preserving local operation gives an approximately returned qubit memory to which the qubit result applies.

A separate result addresses higher-dimensional memories with a specified, exactly preserved matched-sector support. In this class, the observed effect of intersector coherence is bounded by coherence lost from the returned memory. The block-coherence functional is established~\cite{xu2020}, and scalar deterministic Kraus patterns have close antecedents~\cite{devicente2017}. The statement here connects the physical source-support condition to the original outcome record and an implementable one-copy comparator. It supplies a structured alternative to a dimension bound, not an extension of the uniform theorem to arbitrary higher-dimensional memories.

Theorem~\ref{thm:uniform} and Corollary~\ref{cor:CHSH} state the low-dimensional result and its Bell consequence. Sections~\ref{sec:reset} and~\ref{sec:survivor} prove it; Theorem~\ref{thm:sectorbudget} gives the separate sector result. Table~\ref{tab:scope} compares their assumptions with the supporting estimates. The formal evidence has the narrower scope stated in Section~\ref{sec:verification}.

\section{Source, records, and return}\label{sec:model}
All systems in the main results are finite dimensional. Write
\begin{equation}\label{eq:source}
\begin{aligned}
\source&=(1-p)\proj{00}+p\proj{\psi^+},\qquad 0<p<1,\\
\ket{\psi^+}&=(\ket{01}+\ket{10})/\sqrt2 .
\end{aligned}
\end{equation}
The source systems are $A,B\simeq\C^2$. The persistent memories are $C_A\simeq\C^d$ and $C_B\simeq\C^N$. The input is $\source\otimes\omega$, with $\omega$ any joint memory state. Every retained classical flag counts toward $d$ or $N$. Disposable local ancillas and discarded environments may have arbitrary finite dimensions.

For each external setting $x$ or $y$ and fresh shared coin $\lambda$, the parties have complete local instruments
\begin{equation}\label{eq:instruments}
\begin{aligned}
\mathcal I_{a|x\lambda}&:AC_A\longrightarrow C_A,\\
\mathcal J_{b|y\lambda}&:BC_B\longrightarrow C_B.
\end{aligned}
\end{equation}
Each map is completely positive, and each outcome sum is trace preserving. There is no communication. The finite shared coin has law $q_\lambda$ and is independent of the source, memory, and external questions; it may be consumed. A general mixture that has a finite-dimensional convex representation can be reduced to a finite one without a uniform cardinality bound.

Let $\mu_{xy}$ be a fixed question law. It may be correlated across parties, but is independent of the physical resources. The same instruments define the subnormalized return branches, recorded behavior, and averaged return channel:
\begin{equation}\label{eq:actualmaps}
\begin{aligned}
\mathcal K_{ab|xy\lambda}(X)
 &= (\mathcal I_{a|x\lambda}\otimes\mathcal J_{b|y\lambda})
       (\source\otimes X),\\
P_\omega(ab|xy)&=\sum_\lambda q_\lambda\tr\mathcal K_{ab|xy\lambda}(\omega),\\
\T(X)&=\sum_{xyab\lambda}\mu_{xy}q_\lambda
                   \mathcal K_{ab|xy\lambda}(X).
\end{aligned}
\end{equation}
Tensor reorderings in this expression are fixed local reorderings. We use half trace norm,
\begin{equation}\label{eq:distances}
\begin{aligned}
\D(X,Y)&=\tfrac12\norm{X-Y}_1,\qquad
\delta=\D(\T\omega,\omega),\\
d_\mu(P,Q)&=\sum_{xy}\mu_{xy}\,
                    \tfrac12\sum_{ab}|P(ab|xy)-Q(ab|xy)|.
\end{aligned}
\end{equation}
The definition of $\D$ also applies to subnormalized positive operators. If some question weights vanish, $d_\mu$ is a pseudometric on the full behavior table and a metric on its restriction to $\supp\mu$. The uniform theorem controls this restriction. The protected-sector theorem uses all setting pairs explicitly.

A \emph{source-only behavior} uses finitely many independent copies of $\source$, freely prepared local ancillas, and shared classical randomness, with no initially entangled auxiliary state. Equivalently, after absorbing the local ancillas into positive-operator-valued measurements (POVMs), it has the form
\begin{equation}\label{eq:sourceonlyform}
Q(ab|xy)=\sum_r\pi_r\tr\!\left[
(M_{a|x,r}\otimes N_{b|y,r})\source^{\otimes n}\right],
\end{equation}
where each local POVM is complete and $\pi_r$ is independent of $x,y$. Protocols using fewer than $n$ copies can discard the unused copies. Preliminary processing occurs before the external questions arrive; all branches produce the original answer alphabets. A finite sequence of such local operations has the form~\eqref{eq:sourceonlyform}. The comparator's working memory is unrestricted. Its design may depend on the given apparatus and $\omega$; the theorem does not give a learning procedure for an unknown memory state.

The return condition is averaged over settings, outcomes, and consumed coins. It permits correlations between the returned memory and these classical variables. In particular, it is not a claim that the complete classical--quantum output factors as $P_\omega\otimes\omega$.

For maps, $\norm{\cdot}_\diamond$ denotes the completely bounded trace norm, including an arbitrary auxiliary reference system. For linear operators, $\norm{\cdot}_{\mathrm{op}}$ is the operator norm. A completely positive (CP) map is a \emph{subchannel} of another when their difference is CP. The notation $\EB$ denotes entanglement-breaking channels and $\SEP$ the cone of separable positive operators; subnormalized operators are included.

%% file: sections/02_uniform_theorem.tex
\section{Uniform removal of small memories}\label{sec:uniform}
\begin{theorem}[Uniform finite-copy extraction]\label{thm:uniform}
Fix $p\in(0,1)$, a finite Bell scenario, and $d\le3$. For every $\eta\in(0,1)$ there is a finite integer $L_d=L_d(p,\eta,k_A)$, where $k_A$ is Alice's number of outcomes, such that every apparatus in Section~\ref{sec:model} with $\dim C_A=d$ admits a source-only behavior $Q$ using at most $L_d+1$ copies and satisfying
\begin{equation}\label{eq:uniform}
d_\mu(P_\omega,Q)\le\eta+L_d\delta.
\end{equation}
The integer is independent of $N$, $\omega$, the instruments, the numbers of settings, Bob's number of outcomes, the number and weights of coin values, and the question law. The same external questions and answers are used. We choose $L_1\le L_2\le L_3$ by increasing these constants when necessary.
\end{theorem}
\begin{figure*}[t]
\centering\includegraphics[width=0.95\textwidth]{figures/finite_copy_comparator.pdf}
\caption{The apparatus and its finite-copy comparator in Theorem~\ref{thm:uniform}. The original complete instruments generate both the classical record and the averaged memory return. The comparator preserves the external questions and answers while consuming finitely many independent source copies; its memory resources need not obey the original catalyst's dimension bound. The diagram illustrates the qualitative theorem and supplies no evaluated copy count or modulus.}\label{fig:comparator}
\end{figure*}

The case $d=1$ follows from free preparation of the separable memory. The proof for $d=2$ is in Section~\ref{sec:reset}; the qutrit reduction is in Section~\ref{sec:survivor}. Appendix~\ref{app:cover} supplies the finite-cover choices and the order of their quantifiers.

\paragraph{Proof strategy.}
The compact space contains only Alice's bounded-dimensional dilations. Near a source--memory product dilation the record already has a one-copy comparator. Away from this set, the source supplies a dominated product reference. For qubit memory, Alice's reference channel approaches the entanglement-breaking set under powers, giving an approximately separable reset. A positive expansion then replaces the memory by a mixture of free seeds and ordinary source rounds. For a qutrit, a rank-one reset may leave a protected plane: its surviving mass is compressed to a qubit and treated by the preceding result. A finite cover makes the copy and drift constants uniform.

If $\mathcal B_{\mathrm{fin}}(\source)$ denotes the union of finite-copy source-only behaviors, then
\begin{equation}\label{eq:modulus}
\begin{aligned}
\dist_{d_\mu}\bigl(P_\omega,\mathcal B_{\mathrm{fin}}(\source)\bigr)
 &\le g_{p,d,k_A}(\delta),\\
g_{p,d,k_A}(\delta)&=\min\!\left\{1,
\inf_{0<\eta<1}[\eta+L_d(p,\eta,k_A)\delta]\right\},\\
\lim_{\delta\downarrow0}g_{p,d,k_A}(\delta)&=0.
\end{aligned}
\end{equation}
No computable global rate, useful numerical copy bound, or power law is supplied. The infimum in Eq.~\eqref{eq:modulus} need not be attained by a finite protocol. At $\delta=0$, Theorem~\ref{thm:uniform} places the behavior in the finite-copy closure. Exact one-copy equality is obtained under the additional support conditions in Section~\ref{sec:sectors} and Appendix~\ref{app:conditioned}.

\subsection{The CHSH consequence}
For uniform binary questions and answers, let
\begin{equation}\label{eq:CHSH}
w(P)=\frac14\sum_{xy}\sum_{a\oplus b=xy}P(ab|xy),
\qquad \Delta=(w(P_\omega)-3/4)_+.
\end{equation}
For $0<p\le2/3$, an explicit symmetric extension of $\source$ is
\begin{equation}\label{eq:Wextension}
\begin{aligned}
\Xi_p&=\frac{3p}{2}\proj{W_3}
                  +\left(1-\frac{3p}{2}\right)\proj{000},\\
\ket{W_3}&=(\ket{100}+\ket{010}+\ket{001})/\sqrt3.
\end{aligned}
\end{equation}
Tracing either Bob copy gives $\source$. Symmetric two-extendibility is preserved under tensor products and implies locality for two settings on that party~\cite{navascues2011}. Free local processing and shared randomness do not enlarge the resulting set of behaviors beyond local measurements on the finite source block. Thus every source-only comparator here has $w(Q)\le3/4$.

\begin{corollary}[Return error for a fixed advantage]\label{cor:CHSH}
For the source range $0<p\le2/3$ and either entire local memory of dimension at most three,
\begin{equation}\label{eq:advantage}
\Delta\le\eta+L_3(p,\eta,2)\delta\qquad(0<\eta<1).
\end{equation}
In particular, if $\Delta>0$, then
\begin{equation}\label{eq:positiveerror}
\delta\ge\frac{\Delta}{2L_3(p,\Delta/2,2)}>0.
\end{equation}
For fixed $p$ and fixed positive advantage, a sequence with $\delta\to0$ must eventually have both total local memory dimensions at least four.
\end{corollary}
\begin{proof}
The winning probability changes by at most $d_\mu$. Apply Theorem~\ref{thm:uniform} and choose $\eta=\Delta/2$. The source is invariant under interchange of Alice and Bob, so either party can be the restricted one.
\end{proof}
The conclusion does not construct a four-dimensional separating apparatus, nor does it assert Bell locality in scenarios with arbitrarily many settings. The parameter $p$ is fixed; uniformity as $p$ approaches an endpoint is not claimed.

\subsection{Why a fixed-point argument is insufficient}
General repair of an approximate fixed point can perturb both state and channel, and its behavior can depend on the joint dimension and locality constraints~\cite{salzmann2024}. Here the given apparatus determines both the Bell effect and the return channel. A replacement must remain a legal source-only experiment and must preserve its external records. We therefore construct that experiment directly. The fixed-apparatus response certificate in Appendix~\ref{app:certificate} is useful for comparison, but its inverse norm alone does not establish the uniform quantifiers above.

%% file: sections/03_source_reset.tex
\section{Source-dependent resets and the qubit proof}\label{sec:reset}
We first construct a completely positive subchannel of the actual averaged return map. Its selection is a mathematical decomposition; the final protocol does not measure which subchannel occurred.

\subsection{Complete dilations with fixed outcome records}
For local memory dimension $d$, an outcome map from $\C^2\otimes\C^d$ to $\C^d$ has Choi rank at most $2d^2$. Pad each outcome to this many Kraus operators. Every complete Alice instrument is represented by an isometry
\begin{equation}\label{eq:dilation}
V:\C^2\otimes\C^d\longrightarrow E_A\otimes\C^d,
\qquad \dim E_A=2d^2 k_A,
\end{equation}
with fixed orthogonal projectors on the $k_A$ outcome blocks of $E_A$. All these dilations form a compact Stiefel space $\Kspace_d$. A continuous choice of canonical Kraus operators is unnecessary: all padded dilations are included.

The projector $\Pi_a$ selects the block carrying the original answer $a$:
\begin{equation}\label{eq:fixedrecord}
\mathcal I_a(X)=\Tr_{E_A}\!\left[
(\Pi_a\otimes I)VXV^\dagger(\Pi_a\otimes I)\right].
\end{equation}
The setting and coin indices are suppressed here. All dilation comparisons retain these projectors.

Let $\Dspace_d$ consist of $J\otimes U$, where $J:\C^2\to E_A$ is an isometry and $U$ is a unitary on $C_A$. This set is compact. If $\norm{V-J\otimes U}_{\mathrm{op}}\le r$, replacing $V$ by $J\otimes U$ changes the final record distribution by at most $r$ in total variation, against any Bob apparatus and joint memory. This follows by applying the isometries to a purification, then discarding systems and measuring the original record projectors.

For the factored dilation, Alice's source POVM is $J^\dagger\Pi_aJ$. Bob can use his original source--memory effect with the freely prepared local state $\omega_{C_B}=\Tr_{C_A}\omega$. These two POVMs on one source copy reproduce the factored behavior. Bob's replacement uses no Alice setting. Thus instruments near $\Dspace_d$ already admit a one-copy source-only comparator.

\subsection{A nonunitary reference away from decoupling}
Fix a center $V\notin\Dspace_d$ and write
\begin{equation}\label{eq:slices}
V_i=V(\ket i\otimes\cdot),\quad
\Phi_i=\Tr_{E_A}\circ\Ad_{V_i},\qquad i=0,1.
\end{equation}
For a Bob dilation $B$, use slices $B_i$ and channels $\Psi_i$ analogously. Each slice is an isometry. We write $\mathcal R\le_{\CP}\mathcal T$ when their difference is completely positive.

\begin{lemma}[Physical product reference]\label{lem:reference}
At every center $V\notin\Dspace_d$, a nonunitary channel $\Phi$ and $\alpha\in\{1-p,1-p/2\}$ can be chosen so that, for every Bob partner, the actual W-source return channel contains the subchannel
\begin{equation}\label{eq:productreference}
\mathcal R_0=\alpha\Phi\otimes\Psi_0.
\end{equation}
For a nearby actual dilation $V'$, the same environment selection gives a genuine dominated subchannel $\mathcal R(V',B)$ with
\begin{equation}\label{eq:referencecontinuity}
\norm{\mathcal R(V',B)-\alpha\Phi\otimes\Psi_0(B)}_\diamond
\le2\norm{V'-V}_{\mathrm{op}}.
\end{equation}
The estimate is independent of Bob's memory dimension.
\end{lemma}
\begin{proof}
If $\Phi_0$ is nonunitary, use the product-source component:
$\mathcal R_0=(1-p)\Phi_0\otimes\Psi_0$.
Otherwise $V_0=u_0\otimes U$ for a unit vector $u_0$ and a unitary $U$. Completeness gives $V_0^\dagger V_1=U^\dagger(\bra{u_0}\otimes I)V_1=0$. Thus the environment projection $Q_E=I-\proj{u_0}$ kills $V_0$ and fixes $V_1$. Retain the whole product-source component and the $Q_E$-projected part of the entangled-source component. At the center this yields
\begin{equation}\label{eq:unitaryanchor}
\begin{aligned}
\mathcal R_0
 &=\bigl[(1-p)\Ad_U+(p/2)\Phi_1\bigr]\otimes\Psi_0,\\
\alpha&=1-p/2,\qquad
\Phi=\frac{(1-p)\Ad_U+(p/2)\Phi_1}{1-p/2}.
\end{aligned}
\end{equation}
If $\Phi$ were unitary, extremality of a unitary channel would give $\Phi_1=\Ad_U$. Then $V_1=u_1\otimes U$ with $u_1\perp u_0$, implying $V\in\Dspace_d$, a contradiction.

For either case load a fixed purification of the mixed source and project its representation environment as just specified. The complementary projection gives a positive remainder, so domination is exact also at $V'$. Changing Alice's isometry changes the resulting contraction dilation by at most $\norm{V'-V}_{\mathrm{op}}$. Expanding $LXL^\dagger-L'XL'^\dagger$ bounds the diamond norm by $2\norm{L-L'}_{\mathrm{op}}$. This estimate includes arbitrary reference systems. The environment projection need not commute with the outcome projectors: it is used only for the unconditioned return decomposition.
\end{proof}

\subsection{Approximately separable resets}
For a nonunitary qubit channel $\Phi$, the established asymptotic entanglement-saving characterization implies that powers approach the entanglement-breaking set~\cite[Proposition 31]{lami2016}. Fix $u\in(0,1)$ and choose $n$ and $E\in\EB$ with
\begin{equation}\label{eq:EBchoice}
\norm{\Phi^n-E}_\diamond\le u/4,
\qquad h=\frac{u\alpha^n}{8n}.
\end{equation}
Average any collection of actual Alice dilations within distance $h$ of the center, with arbitrary correlated Bob partners. Because $\Phi$ is common to the cell, Eq.~\eqref{eq:referencecontinuity} gives
\begin{equation}\label{eq:averageref}
\norm{\overline{\mathcal R}-\alpha\Phi\otimes\overline\Psi}_\diamond
\le2h.
\end{equation}
Telescoping powers of trace-nonincreasing completely positive maps then yields
\begin{equation}\label{eq:reseterror}
\norm{\overline{\mathcal R}^{n}
 -\alpha^nE\otimes\overline\Psi^{n}}_\diamond
\le2nh+\alpha^n u/4\le\alpha^n u/2.
\end{equation}
For every normalized input $\sigma$, its actual output trace is at least $\alpha^n/2$, and the normalized output has trace distance at most $u$ from a separable state. Indeed, trace matching in Eq.~\eqref{eq:reseterror} bounds that distance by $(u/2)/(1-u/2)\le u$.

If the cell carries mass $s$ in the actual setting/coin law, its averaged subchannel is $s\overline{\mathcal R}\le_{\CP}\T$. Hence
$(s\overline{\mathcal R})^n\le_{\CP}\T^n$, with output trace at least $(s\alpha)^n/2$. The relative normalized error remains $u$: the factor $s^n$ cancels. One must group nearby Alice dilations \emph{before} averaging their Bob partners. Arbitrary ungrouped shared-random mixtures need not be product channels.

\subsection{A deterministic source-only preparation}
\begin{lemma}[Free preparation after a virtual reset]\label{lem:renewal}
Suppose $\mathcal S\le_{\CP}\mathcal M=\T^n$, every normalized input has $\tr\mathcal S(\sigma)\ge q>0$, and every normalized $\mathcal S$ output is within $u$ of a separable state. Then for every integer $k\ge1$ a source-only behavior using at most $kn+1$ copies satisfies
\begin{equation}\label{eq:renewalbound}
d_\mu(P_\omega,Q)\le u+(1-q)^k+kn\delta.
\end{equation}
\end{lemma}
\begin{proof}
Put $\mathcal R=\mathcal M-\mathcal S$. The noncommuting identity
\begin{equation}\label{eq:renewal}
\mathcal M^k=\mathcal R^k+
 \sum_{j=0}^{k-1}\mathcal M^{k-1-j}\mathcal S\mathcal R^j
\end{equation}
decomposes $\mathcal M^k\omega$ into positive terms. The first has trace at most $(1-q)^k$. In every other term replace the normalized $\mathcal S$ output by a separable state, keeping its actual trace; replace the tail by any separable state of the same trace. The weights add to one. Subsequent powers of $\mathcal M$ contract trace distance, so the total error is at most $u+(1-q)^k$.

Each separable seed has a finite convex decomposition into product states. The seed states and mixture weights are fixed from the specified apparatus and $\omega$ before a run. The parties use shared randomness to sample a term and a product component, prepare that seed, and execute the indicated number of original rounds with fresh source copies. Internal question pairs and coins are sampled from the known joint law before the external questions arrive. They then receive those external questions and apply the original final instruments. The tail also produces an answer. The protocol never observes $\mathcal S$ or $\mathcal R$; the decomposition labels are precomputed mixture choices, not measured success events. Finally,
$\D(\T^{kn}\omega,\omega)\le kn\delta$ by telescoping and contractivity.
\end{proof}

This is the operational use of a positive renewal expansion. The reset output may depend on its input; it need not be a fixed replacer state, and the joint return channel need not mix to a unique stationary state. Applying Lemma~\ref{lem:renewal} to one cell of a finite cover of $\Kspace_2\setminus\{\dist(V,\Dspace_2)<\eta/4\}$ proves the qubit case of Theorem~\ref{thm:uniform}. The explicit choices appear in Appendix~\ref{app:qubitcover}.

%% file: sections/04_survivor_compression.tex
\section{Protected qutrits and surviving mass}\label{sec:survivor}
A nonunitary qutrit channel can preserve an entangled qubit indefinitely. The qubit reset argument therefore cannot be applied unchanged. The needed alternative follows from established peripheral channel structure: Theorem~32 of Lami and Giovannetti~\cite{lami2016} and Theorem~8 of Wolf and P\'erez-Garc\'ia~\cite{wolf2010}.

\begin{lemma}[Qutrit channel alternative]\label{lem:qutrit}
For a nonunitary qutrit channel $\Phi$, either powers approach the entanglement-breaking set, or its complex Kraus span contains a nonzero rank-one operator.
\end{lemma}
\begin{proof}
If the first alternative fails, compactness gives a limit point outside the entanglement-breaking set. Proposition~29 of Ref.~\cite{lami2016} then excludes entanglement-breaking limit points altogether, so Theorem~32 gives a noncommutative protected factor. A three-dimensional factor would make the channel unitary. In dimension three the remaining possibility is a single two-dimensional factor with a one-dimensional cofactor and no partner to permute with. Equation~(45) of Ref.~\cite{lami2016} therefore gives a unitary restriction on the full matrix algebra supported on its projection $P$. The restricted channel has rank-one Choi matrix, so every restricted Kraus operator satisfies $K_iP=c_iUP$. The global Kraus span has dimension at least two, so the scalar restriction functional has a nonzero kernel element $A$. Then $AP=0$ and $\rank A=1$. This argument allows a transient remaining level and does not require a faithful full-space stationary state.
\end{proof}
The alternatives need not be exclusive. Normalize the coefficients of $A$ in a complete Kraus family; unitary mixing of that family makes it one Kraus operator. Its kernel is a two-dimensional plane, so this direction has no state-independent positive probability. A protected qubit can remain in that plane indefinitely. The next lemma keeps that surviving mass.

\subsection{A dimension-descent lemma}
The next statement retains all the dark-state mass. It applies in any local dimension for which a lower-dimensional uniform extraction theorem is already available.

\begin{lemma}[Averaged-survivor compression]\label{lem:descent}
Let $\T$ and its record map come from a physical source apparatus. Suppose $\mathcal S\le_{\CP}\T$ and a completely positive reference $\mathcal S_0$ obey
\begin{equation}\label{eq:resetpremise}
\begin{gathered}
\mathcal S_0(X)\in\SEP\quad(X\ge0),\qquad
\mathcal S_0^*(I)=a(Z\otimes I_B),\quad a>0,\\
\norm{\mathcal S-\mathcal S_0}_\diamond\le b,
\end{gathered}
\end{equation}
where $Z$ is a rank-one Alice projection. The cone $\SEP$ includes subnormalized separable operators. Suppose the same-source extraction statement in dimension $d-1$ has tolerance $\theta$ and copy/drift constant $\ell$. Then for each integer $n\ge1$ there is a source-only behavior with the same scenario and
\begin{equation}\label{eq:descent}
\begin{aligned}
d_\mu(P_\omega,Q)\le{}&\frac{n-1}{2}\delta+\theta+\frac\ell n\\
&+2(1+\ell)\sqrt{\frac{1/n+b}{a}}+\frac{n-1}{2}b.
\end{aligned}
\end{equation}
At most $\max\{n,\ell+1\}$ source copies suffice.
\end{lemma}
\begin{proof}
Set $\mathcal R=\T-\mathcal S$ and form the subnormalized averaged survivor and the normalized averaged actual state,
\begin{equation}\label{eq:survivors}
W_n=\frac1n\sum_{j=0}^{n-1}\mathcal R^j\omega,
\qquad \Omega_n=\frac1n\sum_{m=0}^{n-1}\T^m\omega.
\end{equation}
The positive expansion is
\begin{equation}\label{eq:positiveexpansion}
\Omega_n=W_n+\frac1n\sum_{m=0}^{n-1}\sum_{j=0}^{m-1}
                 \T^{m-1-j}\mathcal S\mathcal R^j\omega.
\end{equation}
In particular, its terms have total trace one. Telescoping gives
\begin{equation}\label{eq:survivordrift}
\begin{aligned}
\T W_n-W_n&=\frac{\mathcal R^n\omega-\omega}{n}+\mathcal S W_n,\\
\tr\mathcal S W_n&=\frac{1-\tr\mathcal R^n\omega}{n},\\
\D(\T W_n,W_n)&\le1/n.
\end{aligned}
\end{equation}
The last inequality follows from
$\norm{\mathcal R^n\omega-\omega}_1\le1+\tr\mathcal R^n\omega$ and
$\norm{\mathcal S W_n}_1=(1-\tr\mathcal R^n\omega)/n$.
No convergence or vanishing of $\mathcal R^n\omega$ is needed.

Write $t=\tr W_n$ and $r=\tr[(Z\otimes I)W_n]$. Equation~\eqref{eq:resetpremise} gives
\begin{equation}\label{eq:sensitiveweight}
ar=\tr\mathcal S_0 W_n\le1/n+bt\le1/n+b.
\end{equation}
Let $P=I-Z$ and let $J:\C^{d-1}\to C_A$ have image $P$. Define local embedding and compression maps
\begin{equation}\label{eq:compression}
\begin{aligned}
\mathcal E(Y)&=JYJ^\dagger,\\
\mathcal C(X)&=J^\dagger PXPJ+\tr(ZX)\proj0.
\end{aligned}
\end{equation}
Both are trace preserving on their respective spaces, and $\mathcal C\mathcal E=\id$. On a joint state the replacement term retains the corresponding Bob conditional operator. Thus it is a local channel, not a postselected projection. With $\widehat W=(\mathcal C\otimes\id)(W_n)$, gentle projection and replacement of the lost trace imply
\begin{equation}\label{eq:compressionerror}
e:=\D\bigl(W_n,(\mathcal E\otimes\id)\widehat W\bigr)
\le2\sqrt{t\,r}\le2\sqrt{(1/n+b)/a}.
\end{equation}
The bound is deliberately loose. For $t>0$, projection of $W_n/t$ costs at most $\sqrt{r/t}$ in half trace norm, and replacement adds at most $r/(2t)$; multiply by $t$. The case $t=0$ is immediate.

Compress the actual Alice instruments,
\begin{equation}\label{eq:compressedinstrument}
\widehat{\mathcal I}_{a|x\lambda}
=\mathcal C\circ\mathcal I_{a|x\lambda}
                  \circ(\id_A\otimes\mathcal E),
\end{equation}
and leave Bob's instruments unchanged. Their outcome sums are trace preserving, the answer labels are unchanged, and the induced return map is
$\widehat\T=(\mathcal C\otimes\id)\T(\mathcal E\otimes\id)$.
Consequently,
\begin{equation}\label{eq:compresseddrift}
\D(\widehat\T\widehat W,\widehat W)\le1/n+e.
\end{equation}
Apply the lower-dimensional theorem to $\widehat W/t$ when $t>0$ and restore its weight $t$. Including the record error from compression gives at most
\begin{equation}\label{eq:weightederror}
e+t\theta+\ell(1/n+e)
\le\theta+\ell/n+(1+\ell)e.
\end{equation}
No inverse power of $t$ remains in this bound.

For every reset term let $Y=\mathcal S(\tau)$ and $Y_0=\mathcal S_0(\tau)$, where $\tau=\mathcal R^j\omega$. Scale $Y_0$ to trace $\tr Y$; if $\tr Y_0=0$, use any separable operator of trace $\tr Y$. The resulting $\widetilde Y$ satisfies
$\D(Y,\widetilde Y)\le b\tr\tau$.
Summing Eq.~\eqref{eq:positiveexpansion}, the total reset replacement cost is at most $(n-1)b/2$. These separable seeds can be sampled in advance and followed by the indicated original source rounds, exactly as in Lemma~\ref{lem:renewal}. The lower-dimensional protocol supplies the survivor's final recorded behavior, weighted by $t$; it does not prepare the survivor's joint quantum state. Mixing these behaviors with the reset terms is normalized and always produces an answer. Finally,
$\D(\Omega_n,\omega)\le(n-1)\delta/2$.
Combining these bounds proves Eq.~\eqref{eq:descent}. No invariant-plane assumption for the actual apparatus was used.
\end{proof}

\subsection{The reset supplied by the W source}
Apply Lemma~\ref{lem:reference} at a qutrit center. If its nonunitary $\Phi$ approaches $\EB$ under powers, Section~\ref{sec:reset} applies unchanged. Otherwise Lemma~\ref{lem:qutrit} supplies a rank-one Kraus-span direction. The source-loaded return dilation can be represented as
\begin{equation}\label{eq:purifiedsource}
\begin{aligned}
\mathsf W(V,B)={}&\sqrt{1-p}\ket{f_0}(V_0\otimes B_0)\\
&+\sqrt{p/2}\ket{f_1}(V_0\otimes B_1+V_1\otimes B_0).
\end{aligned}
\end{equation}
The vectors $f_0,f_1$ are orthogonal representation labels, not physical resources supplied to the parties. In the nonunitary-anchor case, an environment contraction in the $f_0$ branch selects the rank-one direction. In the unitary-anchor case, use the subspace spanned by $f_0\otimes u_0$ and $f_1\otimes u_0^\perp$; this kills the unwanted $B_1$ term at the center. A contraction normalized in this source-loaded environment selects $A\otimes B_0$, with $\rank A=1$ and $A^\dagger A=cZ$, $0<c\le1$. Thus $c$ includes the source weights.

Keeping this contraction fixed near the center gives an actual subchannel with reference
\begin{equation}\label{eq:rankonereference}
\begin{gathered}
\mathcal S_0=\Ad_A\otimes\Psi_0,\\
\norm{\mathcal S(V',B)-\mathcal S_0(V,B)}_\diamond
\le2\norm{V'-V}_{\mathrm{op}}.
\end{gathered}
\end{equation}
The reference outputs are separable and its effect is $cZ\otimes I$. For a cell of probability $s$ and radius $h$, conditional averaging leaves the same $A$ and gives parameters
\begin{equation}\label{eq:scaledcell}
a=sc,\qquad b\le s\varepsilon,\qquad\varepsilon=2h.
\end{equation}
The factor $s$ in the absolute perturbation bound is essential. Appendix~\ref{app:qutritcover} chooses $h$ before the cover size is known, then takes $n$ proportional to $1/(sc)$. Lemma~\ref{lem:descent} and the already proved qubit theorem give the qutrit case without discarding a dark-state tail.

%% file: sections/05_protected_sectors.tex
\section{Readout from protected matched sectors}\label{sec:sectors}
The four-dimensional channel $\id_2\otimes\mathcal D_2$, with $\mathcal D_2$ completely depolarizing, illustrates a boundary of the preceding proof. It preserves a logical qubit, while every nonzero operator in its Kraus span, $I_2\otimes M_2$, has rank at least two. Such a reset may output entanglement and cannot simply be replaced by a free state. This is a limitation of the reset argument, not a catalytic Bell separation.

We now give a complementary readout result under a structural support assumption. It does not require a lower eigenvalue bound for the memory, but it does require exact preservation of the whole specified code.

\subsection{Matched codes and a source-support condition}
Let the occupied local memories have orthogonal decompositions
\begin{equation}\label{eq:matchedcodes}
\begin{gathered}
C_A=\bigoplus_{i=1}^s A_i,\quad \dim A_i=q,\qquad
C_B=\bigoplus_{i=1}^s B_i,\\
\mathcal L=\bigoplus_{i=1}^s M_i,\qquad
M_i\subset A_i\otimes B_i.
\end{gathered}
\end{equation}
Each $M_i$ is nonzero, and every nonzero vector of $M_i$ has Schmidt rank $q$ on Alice. The Bob space $B_i$ is the span of the Bob supports of $M_i$. All Alice sectors have the same dimension; Bob sector dimensions may differ. The codes need not share one aligned tensor factor. The case $q=1$ is allowed.

For this section the independent source $\rho$ may be more general than Eq.~\eqref{eq:source}. On its occupied local spaces, let $S=\supp\rho$. Assume there are an orthonormal Alice basis $a_0,\ldots,a_{d_A-1}$ and source vectors with
\begin{equation}\label{eq:anchor}
\begin{gathered}
a_0\otimes b_0\in S,\quad b_0\ne0,
\qquad(\bra{a_0}\otimes I)S=B,\\
a_t\otimes g_t+\sum_{u<t}a_u\otimes g_{tu}\in S,
\qquad g_t\ne0\quad(t\ge1).
\end{gathered}
\end{equation}
This is an algebraic condition on support, not a source component that the parties are permitted to filter. The W source satisfies it.

Let $V_{x\lambda}$ and $B_{y\lambda}$ be the actual complete dilations, with their original record projectors. For every positive-weight coin and every setting pair impose
\begin{equation}\label{eq:wholecode}
(V_{x\lambda}\otimes B_{y\lambda})(S\otimes\mathcal L)
\subset E_A\otimes E_B\otimes\mathcal L.
\end{equation}
All setting pairs are relevant here; take $\mu$ of full support. The input $\omega$ can be any density operator supported in $\mathcal L$, including a singular one. Approximate return of this one state does not imply Eq.~\eqref{eq:wholecode}.

For the code projectors $P_i$, use the established block $\ell_1$ coherence~\cite[Proposition 1, Eq.~(16), and Appendix A]{xu2020}, whose two-subspace trace-norm antecedent appears in \citet[Section V]{aberg2006}:
\begin{equation}\label{eq:blockcoherence}
\begin{gathered}
\omega_{ij}=P_i\omega P_j,\qquad
\deph\omega=\sum_i\omega_{ii},\\
\Cblk(\omega)=\sum_{i\ne j}\norm{\omega_{ij}}_1.
\end{gathered}
\end{equation}

\begin{theorem}[Original-record coherence budget]\label{thm:sectorbudget}
Under Eqs.~\eqref{eq:matchedcodes}--\eqref{eq:wholecode}, the behavior $Q_\omega=P_{\deph\omega}$ is reproducible from one copy of $\rho$ with local measurements and shared randomness. For the actual record and return maps,
\begin{equation}\label{eq:sectorbudget}
\begin{aligned}
d_\mu(P_\omega,Q_\omega)
&\le\tfrac12\bigl[\Cblk(\omega)-\Cblk(\T\omega)\bigr]\\
&\le(s-1)\D(\T\omega,\omega).
\end{aligned}
\end{equation}
The prefactor $1/2$ is sharp for this specified comparator $Q_\omega=P_{\deph\omega}$. This does not assert optimality of the distance to the entire source-only set, or of the return-error coefficient $s-1$.
\end{theorem}

\subsection{The physical sector structure}
The next lemma isolates the physical input to the coherence argument. Let $Q_j$ denote the local projector onto $A_j$; it is distinct from the bipartite code projector $P_j$ onto $M_j$.

\begin{lemma}[Source-induced sector structure]\label{lem:sectorstructure}
Under Eqs.~\eqref{eq:matchedcodes}--\eqref{eq:wholecode}, for each positive-weight coin there is a map $f_\lambda$ of sector labels, independent of both questions, such that
\begin{equation}\label{eq:sectorfactor}
V_{x\lambda}|_{A\otimes A_i}
=J_{x\lambda,i}\otimes U_{x\lambda,i}.
\end{equation}
Here $U_{x\lambda,i}:A_i\to A_{f_\lambda(i)}$ is a unitary identification and $J_{x\lambda,i}:A\to E_A$ is an isometry. Every Bob source slice maps the occupied $B_i$ into $E_B\otimes B_{f_\lambda(i)}$. Moreover,
\begin{equation}\label{eq:mergeorthogonality}
f_\lambda(i)=f_\lambda(j),\quad i\ne j
\quad\Longrightarrow\quad
J_{x\lambda,i}^\dagger J_{x\lambda,j}=0.
\end{equation}
No factorization of Bob's internal dilation is required.
\end{lemma}

\begin{proof}
Fix a sector $i$, a coin and a setting pair, and suppress those indices. Normalize the source anchor $b_0$. Split the Alice and Bob Kraus components of the anchor slices by output sector. A nonzero Alice component $A_j:A_i\to A_j$ is invertible. Indeed, if it were singular, each matched output vector on $M_i$ would have Schmidt rank below $q$ and hence would be zero; unmatched outputs vanish by code preservation. Summing squared norms over Bob's complete anchor Kraus family would then give $(A_j\otimes I)v=0$ for every $v\in M_i$. Any nonzero such $v$ has full Alice Schmidt rank, forcing $A_j=0$.

Choose one invertible component into sector $j$. The unmatched-sector equations force every Bob component into $k\ne j$ to vanish on the occupied $B_i$. Completeness then excludes every other Alice output sector. Thus the anchor has a deterministic destination. Alice determines that destination from $x,\lambda,i$, and Bob from $y,\lambda,i$. Preservation for every setting pair makes their destinations agree on one map $f_\lambda(i)$ independent of $x,y$.

Write the Bob anchor isometry as $W_0:B_i\to E_B\otimes B_j$. Its partner space
\begin{equation}\label{eq:partnerspace}
\{A:A_i\to A_j:(A\otimes W_0)M_i\subset E_B\otimes M_j\}
\end{equation}
has dimension at most one. Every nonzero member is invertible by the preceding rank argument. Two independent square complex matrices, one invertible, have a nonzero singular linear combination, obtained from an eigenvalue of their ratio. Alice's anchor Kraus operators are therefore proportional; completeness makes their common factor a unitary $U_i:A_i\to A_j$. The anchor slice has the form $V_0=u_0\otimes U_i$, with $\norm{u_0}=1$.

To extend this conclusion to the entire source, let $V_t=V(\ket{a_t}\otimes\cdot)|_{A_i}$ and $W_b=B(\ket b\otimes\cdot)|_{B_i}$. The full Alice isometry gives $V_0^\dagger V_t=\delta_{0t}I$. Because $U_i$ is onto $A_j$, the \emph{projected} anchor contraction satisfies
\begin{equation}\label{eq:projectedanchor}
L_0=(\bra{u_0}\otimes Q_j),\qquad
L_0V_t=\delta_{0t}U_i.
\end{equation}
For $\psi\in S$, apply $L_0$ to the Alice output in Eq.~\eqref{eq:wholecode}. The output-sector projection selects $M_j$ and the contraction selects only the $a_0$ source slice. Thus
\begin{equation}\label{eq:bobcompatibility}
(U_i\otimes W_{b_\psi})M_i\subset E_B\otimes M_j,
\quad b_\psi=(\bra{a_0}\otimes I)\psi.
\end{equation}
By source-slice surjectivity, $b_\psi$ ranges over $B$. Since $U_i$ is invertible and $B_i$ is the span of the Bob supports of $M_i$, every $W_b$ maps $B_i$ into $E_B\otimes B_j$.

Now induct through the triangular source vectors. Subtract the already factored lower slices. The pivot term $(V_t\otimes W_{g_t})M_i$ must remain in the code. The nonzero pivot $g_t$ gives a scaled Bob isometry with output in $B_j$, so Alice's other output sectors vanish. For this pivot, form the partner space with $W_{g_t}$ in place of $W_0$. It contains $U_i$ by Eq.~\eqref{eq:bobcompatibility}, and its nonzero members are again invertible. It therefore equals $\C U_i$. Every environment component of $V_t$ is proportional to $U_i$, proving $V_t=u_t\otimes U_i$. Isometry gives $\langle u_t,u_u\rangle=\delta_{tu}$, so the vectors $u_t$ define $J_i$. The factors can be chosen from Alice's dilation alone, up to a local phase, and therefore require no Bob setting.

Finally, orthogonality of distinct input sectors in the full Alice isometry gives
$(J_i^\dagger J_k)\otimes(U_i^\dagger U_k)=0$ whenever their output sector agrees. The second factor is invertible, proving Eq.~\eqref{eq:mergeorthogonality}.
\end{proof}

The scalar common-pattern structure has a close antecedent in the characterization of fully incoherent operations by \citet[Theorem 16]{devicente2017}. Lemma~\ref{lem:sectorstructure} derives the required block structure from the source support and the complete physical apparatus; it does not assume that structure as an independent channel model.

\subsection{Comparator and coherence accounting}
\begin{proof}[Proof of Theorem~\ref{thm:sectorbudget}]
The dephased memory need not be separable. Instead sample sector $i$ with probability $p_i=\tr\omega_{ii}$. Alice uses the source POVM $J_{x\lambda,i}^\dagger\Pi_aJ_{x\lambda,i}$. Bob reduces his original source--memory effect with the local ancillary state
$\tau_{B_i}=\Tr_{A_i}(\omega_{ii}/p_i)$.
Extend $\tau_{B_i}$ by zero to $C_B$ and write Bob's original effect as $E_{b|y\lambda}=\mathcal J_{b|y\lambda}^*(I)$. His source-only effect is
\begin{equation}\label{eq:bobcomparator}
\begin{aligned}
R_i&=I_B\otimes\tau_{B_i}^{1/2},\\
F_{b|y\lambda,i}&=\Tr_{C_B}[R_iE_{b|y\lambda}R_i].
\end{aligned}
\end{equation}
These effects are positive, sum to $I_B$, and depend only on Bob's setting and the shared labels. Together with Alice's effects and the pre-sampled distribution of $i,\lambda$, they reproduce the diagonal-sector probabilities by partial trace. Zero-weight sectors are omitted. The implementation supplies local states and shared randomness rather than the entangled state $\deph\omega$.

Fix a setting pair and coin, and sum outcomes for the return channel. An off-diagonal block $\omega_{ij}$ has two possible fates (Fig.~\ref{fig:sector-fates}). If $f_\lambda(i)\ne f_\lambda(j)$, the final memory sectors are orthogonal and its contribution to every recorded probability vanishes after tracing the memory. If the sectors merge, Eq.~\eqref{eq:mergeorthogonality} kills its \emph{unconditioned} return output, while individual record outcomes can depend on it. Trace-norm contraction on the Hermitian pair $\omega_{ij}+\omega_{ji}$ bounds the resulting record distance by $\norm{\omega_{ij}}_1$.

Define the averaged merge budget
\begin{equation}\label{eq:mergebudget}
m_\omega=\sum_\lambda q_\lambda
\sum_{i<j:\,f_\lambda(i)=f_\lambda(j)}\norm{\omega_{ij}}_1.
\end{equation}
Convexity gives $d_\mu(P_\omega,Q_\omega)\le m_\omega$. Diagonal blocks remain diagonal, merged off-diagonal blocks vanish, and unmerged pairs contract. Applying contraction to each Hermitian two-block pair, followed by triangle inequalities over pairs and branches, yields
\begin{equation}\label{eq:coherenceloss}
\Cblk(\T\omega)\le\Cblk(\omega)-2m_\omega.
\end{equation}
For $X\ge0$, block Cauchy--Schwarz gives
$\norm{P_iXP_j}_1\le\sqrt{\tr X_{ii}\tr X_{jj}}$, hence
$\Cblk(X)\le(s-1)\tr X$.
Using the positive and negative parts of a Hermitian $Z$ gives $\Cblk(Z)\le(s-1)\norm Z_1$. The reverse triangle inequality then proves
\begin{equation}\label{eq:blocklipschitz}
|\Cblk(\omega)-\Cblk(\T\omega)|
\le2(s-1)\D(\T\omega,\omega).
\end{equation}
These estimates prove both inequalities. The following example attains the half-loss bound for the specified comparator.
\end{proof}

\begin{figure*}[t]
\centering\includegraphics[width=0.95\textwidth]{figures/sector_fates.pdf}
\caption{The two fates of an off-diagonal sector pair in Theorem~\ref{thm:sectorbudget}. Distinct output labels remove the pair from the classical record after tracing memory. Merged labels can contribute to individual outcomes, while orthogonality of the source-environment factors removes the pair from the unconditioned return. The same merged pairs determine both sides of the coherence budget. Exact whole-code preservation and the source-support hypotheses are required.}\label{fig:sector-fates}
\end{figure*}

\subsection{A two-sector illustration}\label{sec:sharpexample}
Let the memory code be $\operatorname{span}\{\ket{00},\ket{11}\}$, with two scalar matched sectors. Each party measures its local label in the $X$ basis and resets it to $\ket0$:
\begin{equation}\label{eq:sharpKraus}
K_+=\ket0\bra+,\qquad K_-=\ket0\bra-.
\end{equation}
These maps are complete. Appending local source-trace Kraus operators makes complete source--memory instruments that ignore the independent source. Every code vector is mapped into the first sector. For input $\proj{\Phi^+}$, equal signs occur with probabilities $1/2,1/2$, while the dephased input gives all four sign pairs with probability $1/4$. The total-variation distance is thus $1/2$. The returned state is $\proj{00}$, so $\Cblk(\omega)=1$ and $\Cblk(\T\omega)=0$. This attains the first inequality of Eq.~\eqref{eq:sectorbudget} for $Q_\omega=P_{\deph\omega}$. The original equal-sign record is itself local: the parties can sample one shared random sign. Thus the example establishes sharpness for that comparator, not a positive minimum distance to all source-only behaviors or a sharp CHSH-advantage bound.

\subsection{Exact return and repeated marginal readout}
If $\omega$ is faithful on its actual support $\mathcal L$ of the specified form and $\T\omega=\omega$, positivity and full-support setting weights imply Eq.~\eqref{eq:wholecode}. Indeed, every positive branch has zero leakage, and $\rho\otimes\omega$ is faithful on $S\otimes\mathcal L$. Thus exact averaged return gives exact one-copy behavior removal in this class. For approximate return, whole-code preservation remains an independent premise.

For the W source with $p\le2/3$, the comparator is CHSH-local, so
\begin{equation}\label{eq:sectorCHSH}
\Delta\le\tfrac12[\Cblk(\omega)-\Cblk(\T\omega)]
\le(s-1)\delta.
\end{equation}
When $s=1$ the record is exactly removable; one does not divide by $s-1$. For predetermined successive apparatuses preserving the same code, let $\omega_{t+1}=\T_t\omega_t$. Telescoping gives
\begin{equation}\label{eq:consumption}
\sum_{t=0}^{n-1}d_{\mu_t}(P_t,Q_t)
\le\tfrac12[\Cblk(\omega_0)-\Cblk(\omega_n)]
\le\frac{s-1}{2}.
\end{equation}
Here $P_t=P_{\omega_t}$ is the unconditioned marginal behavior, each round uses a fresh independent source, and $\Delta_t=(w(P_t)-3/4)_+$. In the stated W-source range, $\sum_t\Delta_t\le(s-1)/2$. The positive part is taken after forming the marginal score. It is not an almost-sure statement or a simulation of the complete joint transcript. The protected-sector theorem concerns classical readout, not closeness of the full quantum return channels.

%% file: sections/06_scope_verification.tex
\section{Scope and relation to neighboring results}\label{sec:scope}
\begin{table*}[t]
\centering\small
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{0.18\textwidth}p{0.29\textwidth}X >{\raggedright\arraybackslash}p{0.17\textwidth}@{}}
\toprule
Result & Source and memory assumptions & Operational conclusion & Principal limitation\\
\midrule
Uniform removal, Theorem~\ref{thm:uniform}
& Single W source, fixed $0<p<1$; one entire local memory has dimension at most three; opposite dimension finite
& Same Bell scenario, at most $L_d+1$ source copies, error $\eta+L_d\delta$; uniform over memory state and apparatus
& Qualitative $L_d$; no unrestricted higher-memory theorem\\[3pt]
Conditioned return bound, Appendix~\ref{app:conditioned}
& Single W source; entire Alice qubit; completely entangled support with positive geometric and marginal parameters
& Original-record one-copy comparator with explicit square-root bound
& Coefficient depends on support conditioning\\[3pt]
Protected-factor quotient, Appendix~\ref{app:quotient}
& Aligned support $M\otimes F$ and full logical Schmidt rank; exact support preservation, or stated quantitative domination
& Removes the logical factor from actual record-and-residual maps; residual memory remains quantum
& Does not make an entangled residual free\\[3pt]
Matched-sector budget, Theorem~\ref{thm:sectorbudget}
& Anchored source support; equal Alice sector ranks; full Schmidt rank in each code; exact whole-code preservation
& One-copy record comparator; half-coherence-loss and $(s-1)\delta$ bounds
& Approximate return alone does not supply code preservation\\
\bottomrule
\end{tabularx}
\caption{The assumptions distinguish four retained forms of memory removal. In every row the given apparatus determines both its return channel and its original outcome records. Formal coverage is narrower than the set of analytic statements in this table; see Section~\ref{sec:verification}.}\label{tab:scope}
\end{table*}

The operational assumptions in Table~\ref{tab:scope} are part of the conclusions' meaning. A source block used by a comparator is a finite collection of fresh copies. The uniform theorem does not treat an arbitrary collective source-block instrument as if its input were the single two-dimensional source in Eq.~\eqref{eq:source}. Nor does the CHSH corollary assert locality for all Bell scenarios.

The dimension bound counts every persistent register. The bounded catalytic-local-operation classes of Lipka-Bartosik et al. use a Schmidt-number resource constraint~\cite{lipka2026}; a fixed Schmidt number does not bound the total retained Hilbert space when classical flags are unrestricted. That work studies exact-return state transformations, whereas the present task concerns recorded Bell behavior under an averaged return condition. Karvonen's cancellation result concerns empirical-model simulations and wirings~\cite{karvonen2021}. These are valuable neighboring formulations, but neither resource accounting nor allowed operations can be substituted silently for the model here.

The proof also distinguishes preservation from readout. A protected entangled subsystem is a familiar possibility in channel structure and nondisturbance theory~\cite{koashi2002,kks2008}. Its mere presence does not establish Bell activation. Conversely, knowing that one memory state has small return error does not force the apparatus to factor uniformly on all inputs. The conditioned estimates in Appendix~\ref{app:quotient} retain the necessary support and domination parameters. The matched-sector result avoids a channel-factorization stability claim by controlling only the actual classical record under exact code preservation.

These results leave three substantive questions open. The finite covers have not been evaluated to obtain a useful numerical $L_d$ or a global power law. An unconditional extension to arbitrary memories of local dimension four is not proved. For the matched-sector theorem, small leakage of one state has not been converted into an eigenvalue-independent approximate-preservation version. No exact or approximate catalytic-versus-finite-copy separator is constructed here.

\section{Verification scope}\label{sec:verification}

\paragraph{Conditioned physical bound.}
The historical Lean development verifies the conditioned W-source estimate in Appendix~\ref{app:conditioned} and its CHSH consequence. Its finite-channel response theorem assumes the bound on every stationary density matrix in Eq.~\eqref{eq:stationarypremise}.

\paragraph{Scalar sector specialization.}
A separate development verifies scalar Kraus completeness, ambient code preservation, code-coordinate Born probabilities, a shared-randomness comparator, and the half-loss bound. It assumes a common deterministic pattern on the code spanned by $\ket{i,i}$ and ignores the source; it does not derive the higher-rank factorization.

\paragraph{Analytic scope.}
The uniform theorem, protected-factor quotient, and general matched-sector theorem are analytic results. Missing Lean coverage is distinct from a missing mathematical proof. Finite controls check examples, not universal quantifiers. Appendix~\ref{app:verification} records the formal endpoints, separate runs, and environment-reproduction limits. This revision claims no new Lean certification.

\section{Discussion}\label{sec:discussion}
The main uniformity comes from a local choice: group instruments in the bounded party's dilation space while leaving the other party arbitrary. The W-source structure supplies a dominated product reference. For a qubit, its noisy local part produces approximately separable resets. For a qutrit, any protected two-dimensional survivor is retained through a trace-preserving compression and handled by the qubit theorem. This yields a source-only experiment with the same final Bell alphabet and a copy bound independent of the opposite memory dimension.

The matched-sector result identifies a different restriction on readout. Coherence between labels that remain distinct cannot enter the classical outcome probabilities after the memory trace. Coherence between labels that merge can enter those probabilities, but is removed from the unconditioned return. Counting the same pairs in both places gives the half-loss bound. Its usefulness depends on the stated source support and code preservation, and it does not eliminate the unresolved higher-memory problem.

\section*{Author contribution and AI involvement}
Mark Gladden directed this research through EQP AI and is responsible for its scientific assessment and submission. AI systems contributed to hypotheses, derivations, proof drafts, literature comparison, controls, formalization, criticism, and writing. Their role extended beyond language editing. Internal AI reviews, including blinded reviews, are not external human peer review; this preparation supplies no independent human validation of the analytic arguments.

\section*{Availability of supporting material}
The editable companion contains the source/version index, claim-to-lineage map, selected unchanged controls and replay results, separate Lean source/receipt selections, and the saved comparison manuscripts and later reading copies. It identifies the unchanged authoritative input archive and records deferred findings. No public archival identifier has been assigned to this manuscript.

%% file: sections/appendix_uniform_cover.tex
\section{Finite-cover choices and uniform quantifiers}\label{app:cover}
The finite-cover argument is qualitative, but the order of its choices is explicit. In particular, neither a neighborhood radius nor a lower-dimensional error tolerance is chosen after observing a rare cell's probability.

\subsection{Qubit cover}\label{app:qubitcover}
Fix $\eta\in(0,1)$, $r=u=\eta/4$, and
\begin{equation}\label{eq:badset}
\Kspace_{d,r}=\{V\in\Kspace_d:\dist(V,\Dspace_d)\ge r\}.
\end{equation}
For $d=2$, each center in this compact set has a neighborhood from Eq.~\eqref{eq:EBchoice}. Choose a finite subcover with $M$ cells and powers $n_j$, and let $n_* =\max_j n_j$. Each center has $\alpha_j\ge1-p$.

Give Alice labels $(x,\lambda)$ their actual marginal weights $\mu_A(x)q_\lambda$. If labels in the bad set have total weight at most $\eta/4$, replace every other dilation by a nearest $J\otimes U$, and the bad labels by any such dilation. The one-copy source-only comparator has weighted distance at most $r+\eta/4=\eta/2$. Bob uses his original effect with $\omega_B$, so the replacement is independent of the remote question.

Otherwise assign bad labels to cells, breaking overlaps by a fixed rule. Some cell has mass $s>\eta/(4M)$. Its block reset has success at least
\begin{equation}\label{eq:qubitq}
q_* =\frac12\left[\frac{(1-p)\eta}{4M}\right]^{n_*}.
\end{equation}
Set
\begin{equation}\label{eq:qubitL}
k=\left\lceil\frac{\log(4/\eta)}{q_*}\right\rceil,
\qquad L_2=n_*k.
\end{equation}
Lemma~\ref{lem:renewal} gives error at most $\eta/2+L_2\delta$ and at most $L_2+1$ copies. If the bad set is empty, $L_2=1$ suffices. This proves the qubit case with a conservative allowance in Eq.~\eqref{eq:uniform}.

The cover involves only $p,\eta,k_A$ and the qubit Alice dilation space. Conditional Bob averages may be correlated with the selected Alice labels through the coin or the question law; they are still channels. No compactness of Bob's space or bound on coin cardinality is used.

\subsection{Qutrit cover}\label{app:qutritcover}
Fix $\theta=\eta/8$ and $\ell=L_2(p,\theta,k_A)$ before constructing the qutrit cover. Choose the integer
\begin{equation}\label{eq:Bbudget}
B=\left\lceil\max\left\{1,\frac{8\ell}{\eta},
                 \frac{512(1+\ell)^2}{\eta^2}\right\}\right\rceil.
\end{equation}
For a rank-one center with strength $c$, take radius
\begin{equation}\label{eq:rankradius}
h=\frac{c\eta}{8B},\qquad \varepsilon=2h.
\end{equation}
This choice is made before knowing the cover size or cell probability. If the selected cell has mass $s>0$, use $a=sc$, $b\le s\varepsilon$, and
\begin{equation}\label{eq:rankn}
n=\left\lceil\frac B{sc}\right\rceil.
\end{equation}
Because $c\le1$ and $s\le1$,
\begin{equation}\label{eq:rareweight}
\begin{aligned}
\frac{1/n+b}{a}&\le\frac1B+\frac\varepsilon c,\\
\frac\ell n&\le\frac\ell B,
\qquad \frac{n-1}{2}b\le\frac{B\varepsilon}{2c}.
\end{aligned}
\end{equation}
The non-drift terms of Lemma~\ref{lem:descent} are consequently bounded by
\begin{equation}\label{eq:budgetsum}
\theta+\frac\ell B+
2(1+\ell)\sqrt{1/B+\varepsilon/c}+
\frac{B\varepsilon}{2c}\le\eta/2.
\end{equation}
The three nonsquare-root terms are at most $3\eta/8$ in total; the square-root term is at most $\eta/8$ with the stated conservative constant.

Centers whose reference powers approach $\EB$ receive the neighborhoods of Eq.~\eqref{eq:EBchoice}, with $u=\eta/4$. Together these two types cover the compact bad set $\Kspace_{3,\eta/4}$. Choose a finite subcover of $M$ centers. As before, small total bad mass gives a one-copy error at most $\eta/2$; otherwise one cell has $s>\eta/(4M)$.

For a rank-one cell $j$, Eq.~\eqref{eq:rankn} is bounded by
\begin{equation}\label{eq:nupper}
n\le N_j:=\left\lceil\frac{4MB}{\eta c_j}\right\rceil.
\end{equation}
For EB-power cells, let $m_*$ be the largest chosen power and take
\begin{equation}\label{eq:qutritEB}
\begin{aligned}
q_*&=\tfrac12[(1-p)\eta/(4M)]^{m_*},\\
k_*&=\lceil\log(4/\eta)/q_*\rceil.
\end{aligned}
\end{equation}
Omit this branch if there are no such cells. Choose $L_3$ to dominate $1$, $L_2(p,\eta,k_A)$, $\ell+1$, each $N_j+\ell+1$, and $m_*k_*$ when present. This simultaneously bounds the source copies and the drift coefficient in every branch. If the qutrit bad set is empty, only the direct comparison and lower-dimensional cases remain, and no reset-cell constants are needed. Equations~\eqref{eq:budgetsum} and~\eqref{eq:qutritEB} give $\eta/2+L_3\delta$, proving Theorem~\ref{thm:uniform} for $d\le3$.

The potentially small factors $s$ and $t=\tr W_n$ play different roles. Equation~\eqref{eq:rareweight} controls the cell mass, while Eq.~\eqref{eq:weightederror} controls the survivor mass. Neither may be dropped before normalization. No usable numerical values for this cover, $M$, or $L_d$ are asserted.

%% file: sections/appendix_supporting_results.tex
\section{Conditioned readout and fixed-apparatus certificates}
\subsection{An explicit support-conditioned bound}\label{app:conditioned}
The uniform theorem removes memory-state conditioning at the cost of a qualitative modulus. A complementary retained estimate has explicit constants on a completely entangled support.

Let $C_A=\C^2$, let $C_B$ be finite, and suppose $\omega$ is supported in a nonzero subspace $M\subset C_A\otimes C_B$ containing no product vector. Set
\begin{equation}\label{eq:conditionparameters}
\begin{aligned}
\beta&=1-\max_{\norm u=\norm v=1}\bra{uv}P_M\ket{uv}>0,\\
m&=\lambda_{\min}(\omega_{C_A})>0,\qquad c=\beta m,\\
K(p,c)&=\frac{1/2+6/c}{1-p}+\frac1p,\\
\ell_M&=\tr[(I-P_M)\T\omega]\le\delta.
\end{aligned}
\end{equation}
With the single source in Eq.~\eqref{eq:source}, the actual complete instruments admit a one-copy source-only comparator with
\begin{equation}\label{eq:conditioned}
d_\mu(P_\omega,Q)
\le\min\left\{1,\sqrt{\frac{96K(p,c)}{c}\ell_M}\right\}.
\end{equation}
Alice's replacement is common to all Bob settings, and Bob's reduced effect uses the fixed local state $\omega_{C_B}$. The statement is about the original outcome environment. It requires no reciprocal of the least positive \emph{joint} eigenvalue of $\omega$, but its coefficient depends on $\beta$ and $m$. In particular, zero support leakage gives exact one-copy reproduction of the recorded behavior even when the memory state itself is not stationary.

The mechanism is a quantitative version of the partner-space restriction. For a rank-one direction $A=\sum_i z_iA_i$ in Alice's Kraus span of a product memory channel, output leakage $\epsilon$ satisfies
\begin{equation}\label{eq:rankoneleakage}
c\norm A_{\mathrm{HS}}^2\le\left(\sum_i|z_i|^2\right)\epsilon.
\end{equation}
For an actual rank-one Kraus operator, its output is product on Alice versus Bob and at least a $\beta$ fraction of its trace lies outside $M$; completeness and the marginal bound give the inequality. Cauchy--Schwarz supplies the coefficient factor for a general span presentation. Applying this estimate to the source-averaged channel and the W-source slices gives a pre-polar approximation to the actual dilation. Polar correction in the unchanged environment and trace-distance contraction give Eq.~\eqref{eq:conditioned}. The archived conditioned-readout derivation in Appendix~\ref{app:verification}, Sections 5--7, gives the branch leakage, source mixing and polar estimates. The historical Lean companion includes the resulting weighted original-record bound with the same constant.

For $p\le2/3$, the one-copy comparator is CHSH-local and
\begin{equation}\label{eq:conditionedCHSH}
\frac{c\Delta^2}{96K(p,c)}\le\ell_M\le\delta.
\end{equation}
This explicit estimate and Theorem~\ref{thm:uniform} have different hypotheses and should not be substituted for each other.

\subsection{Response certificates for a fixed apparatus}\label{app:certificate}
Let $F$ be the actual winning effect, so $w(\omega)=\tr(F\omega)$, and suppose
\begin{equation}\label{eq:stationarypremise}
\tr(F\sigma)\le b\quad\text{for every density matrix }\sigma
\text{ with }\T\sigma=\sigma.
\end{equation}
For a finite channel, its Ces\`aro projection $\Pi$ is CPTP, and the fundamental map
$Z=(I-\T+\Pi)^{-1}$ exists. This is the established fixed-point perturbation framework of Szehr and Wolf~\cite[Eq.~(2)]{szehr2013}. Set $\overline F=\Pi^*F$ and $H=Z^*(F-\overline F)$. Then $\overline F\le bI$ and
\begin{equation}\label{eq:certificate}
F\le bI+(I-\T^*)H.
\end{equation}
Since $\omega-\T\omega$ is traceless, centering the spectrum of $H$ gives
\begin{equation}\label{eq:certificatebound}
(w(\omega)-b)_+\le\osc(H)\delta,
\qquad\osc(H)=\lambda_{\max}(H)-\lambda_{\min}(H).
\end{equation}
This proof allows multiple stationary states and nontrivial peripheral eigenvalues; it does not require ordinary convergence of powers.

For completeness, the optimal coefficient has a finite-dimensional dual
characterization. Write $\mathcal A=I-\T$ and $G=F-bI$. Consider
\begin{equation}\label{eq:certificateprimal}
\begin{aligned}
\sup\quad&\tr(GX)\\
\text{subject to}\quad&X,U,V\succeq0,\quad
  \mathcal A X=U-V,\quad\tr(U+V)\le2.
\end{aligned}
\end{equation}
Writing $X=t\omega$ shows that feasibility is $t\delta(\omega)\le1$.
Directions with $\delta=0$ have nonpositive objective by
Eq.~\eqref{eq:stationarypremise}; the zero feasible point implements the
positive-part convention. Thus the value is the supremum of
$(w(\omega)-b)_+/\delta(\omega)$ over $\delta(\omega)>0$, taken to be zero
when this domain is empty. A sufficiently small $X=\epsilon I\succ0$ and
strictly positive $U,V$ with difference $\mathcal A X$ give strict
feasibility. Equation~\eqref{eq:certificatebound} bounds the objective.
Semidefinite strong duality therefore gives equality with the attained dual
\begin{equation}\label{eq:certificatedual}
\min\{2\tau:-\tau I\preceq H\preceq\tau I,
              \ \mathcal A^*H\succeq G\}.
\end{equation}
Since $\mathcal A^*I=0$, adding a scalar multiple of $I$ centers $H$ without
changing the certificate. The least $2\tau$ is consequently the least
certificate oscillation. Applying this characterization with threshold
$3/4+\eta$ to Eq.~\eqref{eq:advantage} gives a certificate with oscillation
at most $L_3(p,\eta,2)$. This positive-slack conclusion does not assert a
uniform zero-slack linear bound.

The selected Lean endpoint proves the conditional response statement with Eq.~\eqref{eq:stationarypremise} explicit. The optimization argument above is analytic.

\section{Removing an aligned protected factor}\label{app:quotient}
For a structured higher-dimensional memory, it can be useful to remove an unread logical factor while retaining an entangled quantum residual. This appendix records the aligned-support result and its conditioning; it does not supply an unconditional dimension-four extension.

Let a local unitary identification give $C_A=Q\otimes F$, $\dim Q=q$, $\dim F=r$, and let
\begin{equation}\label{eq:alignedcode}
\mathcal L=M\otimes F,\qquad M\subset Q\otimes C_B,
\end{equation}
where every nonzero vector of $M$ has full Schmidt rank $q$ on $Q$. Tensor factors are reordered in one fixed way. Assume the source condition in Eq.~\eqref{eq:anchor} and exact preservation of $S\otimes\mathcal L$ by every complete branch. The same conclusion follows from exact averaged return of a state faithful on this specified support when all relevant setting pairs have positive weights; a zero-weight setting requires its own preservation premise.

Expand Alice's anchor slice in its input/output $F$ and environment indices. Each $Q$-matrix belongs to one fixed-Bob partner space on $M$. The singular-matrix argument used in Eq.~\eqref{eq:partnerspace} makes that space at most one dimensional. Completeness therefore gives an anchor $U_Q\otimes J_0$. The surjective anchor slice and triangular source vectors propagate it to the complete actual dilation:
\begin{equation}\label{eq:quotientfactor}
V_{x\lambda}=U_{Q|x\lambda}\otimes J_{AF|x\lambda}.
\end{equation}
Keep the original outcome projectors and Bob's unchanged instrument. With $\mathcal C_Q=\Tr_Q$, the induced record-and-residual maps obey, on all operators,
\begin{equation}\label{eq:intertwining}
\mathcal C_Q\circ\mathcal K_{ab|xy\lambda}
=\widehat{\mathcal K}_{ab|xy\lambda}\circ\mathcal C_Q.
\end{equation}
Thus $\tau=\Tr_Q\omega$ produces exactly the original behavior in the reduced apparatus, and $\widehat\T\tau=\tau$ under exact return. The state $\tau$ can remain entangled across $F:C_B$; it is not a free initial state. This is a physical, outcome-preserving quotient within the broader nondisturbance and private/correctable-subsystem setting~\cite{koashi2002,kks2008,beny2009}.

For a quantitative variant, retain the aligned input support $\omega=P_{\mathcal L}\omega P_{\mathcal L}$, but do not assume exact preservation of $\mathcal L$. Set $q=2$ and use the single W source. Choose a state $\sigma$ supported in $M$ and a faithful $\tau_F$ such that
\begin{equation}\label{eq:probe}
\omega\ge\nu(\sigma\otimes\tau_F),\qquad0<\nu\le1.
\end{equation}
The product on the right is an analytic test state, not a supplied resource. Define $\beta$ from $M$ as in Eq.~\eqref{eq:conditionparameters}, $m=\lambda_{\min}(\sigma_Q)$, $c=\beta m$, $t=\lambda_{\min}(\tau_F)>0$, and
\begin{equation}\label{eq:quotientE}
\begin{aligned}
\ell_{\mathcal L}&=\tr[(I-P_{\mathcal L})\T\omega]\le\delta,\\
E&=\min\left\{1,\sqrt{\frac{96K(p,c)}{\nu t c}\ell_{\mathcal L}}\right\}.
\end{aligned}
\end{equation}
There is one complete reduced Alice instrument, independent of Bob's setting, for which the weighted half-trace distance between the original and reduced \emph{joint classical-record and residual-quantum} outputs is at most $E$. Its return error is at most $\delta+E$. For $r=2,3$, Theorem~\ref{thm:uniform} then yields
\begin{equation}\label{eq:quotientextraction}
d_\mu(P_\omega,Q)
\le\min\{1,\theta+L_r\delta+(1+L_r)E\},
\end{equation}
using at most $L_r(p,\theta,k_A)+1$ source copies.

The conditioning can be seen directly. Positivity transfers leakage to the probe with factor $1/\nu$. Purify $\tau_F$ as $\sum_f\sqrt{t_f}\ket{f,f}$ in its eigenbasis. Treat the reference and output flag as environment for the logical qubit. The inherited physical leakage estimate gives, branchwise, a source map $Z$ and unitary $U$ with
$e^2\le6K(p,c)\ell_{xy\lambda}(\sigma\otimes\tau_F)/c$ and
$\norm{\widetilde V-Z\otimes U}_{\mathrm{HS}}^2\le4e^2$.
Unvectorizing each flag column divides it by $\sqrt{t_f}$, so the squared error grows by at most $1/t$. The resulting product approximation is within $2e/\sqrt t$ in operator norm of the actual isometry. Extending the flag map's polar part to an isometry costs at most the same error. Thus the corrected flag map $J$ obeys
\begin{equation}\label{eq:quotientop}
\norm{V-U\otimes J}_{\mathrm{op}}
\le\sqrt{\frac{96K(p,c)}{\nu t c}\ell_{xy\lambda}(\omega)}.
\end{equation}
This choice uses Alice's dilation and the fixed probe, not Bob's setting. The forward isometry-to-output estimate, within the standard dilation-continuity framework~\cite{ksw2008}, retains references and the original outcome projectors. Convexity and weighted Cauchy--Schwarz produce $E$. Partial trace gives the return comparison, and Theorem~\ref{thm:uniform} gives Eq.~\eqref{eq:quotientextraction}. The archived aligned-quotient derivation listed in Appendix~\ref{app:verification} gives the full flag lift and residual-output argument in Sections 5.1--5.4.

A faithful state on the aligned support admits some $\nu>0$, but there is no dimension-only positive lower bound for it. The retained controlled-NOT family has fixed $\beta=m=t=1/2$, $\nu=s\downarrow0$, and $\ell_{\mathcal L}=\delta=s/2$, while its Alice channel stays a fixed distance from a logical-product form. It excludes dropping the faithfulness factor from a uniform \emph{channel-factorization} statement. It does not exclude a differently proved behavior-only estimate and is not a Bell separator.

\section{Protected-sector controls and tensor blocks}
\subsection{A nonaligned higher-rank code}\label{app:nonaligned}
Let Alice have three two-dimensional sectors and Bob have sectors of dimensions $2,2,3$. Take Bell rays $\chi_0,\chi_1$ in the first two matched sectors, and in the third use
\begin{equation}\label{eq:nonalignedcode}
v_0=(\sqrt2\ket{0,0}-\ket{1,1})/\sqrt3,
\qquad
v_1=(\ket{0,1}-\sqrt2\ket{1,2})/\sqrt3.
\end{equation}
Every nonzero $av_0+bv_1$ has rank two: the three two-by-two minors of its unnormalized coefficient matrix are $-\sqrt2a^2,-2ab,-\sqrt2b^2$. The total code has dimension four and has full local supports $\C^6$ and $\C^7$; it does not fill their 42-dimensional tensor product. It cannot have the nontrivial aligned form in Eq.~\eqref{eq:alignedcode} with full occupied Alice space. Logical rank two would require flag dimension three, incompatible with code dimension four; logical rank three or six is incompatible with its Schmidt-rank-two vectors.

On sectors $0,1$, Alice measures the label in $Z$ or $X$, Bob in $\cos\vartheta Z\pm\sin\vartheta X$, and both reset the label to sector zero while retaining the internal logical state. Sector two is retained with deterministic answer zero. These are complete local instruments; the independent source is ignored in this control. In the code basis $\chi_0,\chi_1,v_0,v_1$, choose
\begin{equation}\label{eq:controlstate}
\omega=\frac t2\begin{pmatrix}1&r\\r&1\end{pmatrix}
\oplus\frac{1-t}{2}I_2,
\quad 0<t,r<1,
\quad\vartheta=\arctan r.
\end{equation}
Activate the apparatus with fresh probability $a$, and otherwise preserve memory and output the deterministic all-zero strategy. The retained direct calculation gives
\begin{equation}\label{eq:controlvalues}
\begin{aligned}
\delta&=\frac{at}{2}\sqrt{1+r^2},\\
\Delta&=\frac{at}{4}\bigl(\sqrt{1+r^2}-1\bigr),\\
\Cblk(\omega)-\Cblk(\T\omega)&=atr.
\end{aligned}
\end{equation}
This is a consumption example: rare activation reduces gain and return error together. The supplied physical control program checks these formulas using the same complete Kraus instruments for return and recorded outcomes. It also includes source-coupled families; source ignorance in this example is not a premise of Theorem~\ref{thm:sectorbudget}.

\subsection{Finite W-source blocks}
Theorem~\ref{thm:sectorbudget}, unlike Theorem~\ref{thm:uniform}, depends on source support rather than a quantitative single-copy slice bound. For $\source^{\otimes m}$, index source basis vectors by subsets. Its support contains vectors of the form
$\sum_{a\subseteq u}\ket a_A\ket{u\setminus a}_B$.
Order subsets by cardinality, with any fixed tie-breaking. The pivot is $\ket u_A\ket\varnothing_B$, and all other Alice indices precede it. The zero-Alice slice spans Bob's full occupied space. Thus Eq.~\eqref{eq:anchor} holds, and the same $(s-1)\delta$ matched-sector bound applies when a fixed finite W block is the fresh source, provided the exact whole-code premise still holds. For $p\le2/3$, its source-only comparator is CHSH-local by tensor stability of Eq.~\eqref{eq:Wextension}. This support argument does not extend the apparatus-uniform low-dimensional theorem to collective block inputs.

%% file: sections/appendix_verification.tex
\section{Formal coverage and reproducibility details}\label{app:verification}
The analytic statements and supplied formal developments have different scopes. The uniform qubit and qutrit theorems, including the finite covers and the source-only renewal/compression constructions, are analytic results. The general protected-factor quotient and matched-sector theorem are also analytic. Neither a finite collection of numerical examples nor a count of Lean modules verifies their universal quantifiers.

The historical accepted Lean packet contains 71 mathematical sources. Its selected scope includes the conditioned W-source actual-instrument bound in Appendix~\ref{app:conditioned} and its CHSH consequence. The source, local completeness, original outcome environment, same replacement across remote settings, input support, and positive geometric/marginal parameters occur in the formal interfaces. Its finite-channel response endpoint assumes a Bell bound for \emph{every stationary density matrix}; it does not formally discharge the full source-specific stationary preparation argument or prove the uniform theorem. This evidence covers Eq.~\eqref{eq:conditioned} under its stated premises. The flag lift and polar estimate in Eq.~\eqref{eq:quotientop} are analytic.

A separate completed three-module development checks a scalar specialization of the protected-sector mechanism. Its code is spanned by $\ket{i,i}$, its explicit local scalar patterns have a common deterministic output-label map, and its independent source is ignored. It proves local Kraus completeness, preservation of every ambient code vector, positive normalized \emph{code-coordinate} Born probabilities and return, an explicit shared-randomness comparator, and the half-coherence-loss inequality using the same Kraus family. Singular code density matrices are included. The pattern assumptions are explicit premises; this development does not derive them from Eq.~\eqref{eq:anchor}.

That scalar supplement does not prove the higher-rank or nonaligned theorem, the general source-coupled comparator, the $(s-1)\delta$ coefficient, the CHSH or finite-source-block consequences, or a sequential joint-transcript result. Although its ambient all-vector preservation identity is proved, a separate ambient density-embedding/Born-trace equality theorem is not packaged. These distinctions prevent a scalar coordinate result from being advertised as full formal verification of Theorem~\ref{thm:sectorbudget}.

The two recorded successful runs are separate: the historical 71-source run and the later three-source run have their own compiler logs and axiom audits. No combined 74-module cold run is claimed. The supplied publication audit reports that all 71 historical source/log pairs and all three later source/log pairs matched the supplied audit hashes. These are source and receipt checks; the present review did not rerun Lean. Both records identify Lean 4.35.0-rc4, but the original complete dependency lockfiles are absent from the supplied package, and their recorded manifest hashes differ. The editing companion therefore provides source and receipt evidence, not a clean-machine-tested formal environment.

The archived preparation replays passed 1,949 qubit, 3,613 qutrit, and 861 matched-sector assertions. Their JSON outputs matched the supplied bytes in that environment. A later matched-sector replay passed the same 861 assertions with absolute differences below $10^{-15}$ in the reported floating-point values. Their tests cover physical subchannels, correlated coins, survivor compression, actual outcome comparators, and code/conditioning boundaries. They do not numerically construct the global covers or certify all opposite dimensions. The companion retains the original outputs and environment receipts.

The two detailed derivations are included under \path{evidence/retained_derivations/}. The conditioned-readout estimate uses Sections 5--7 of \path{C115-review-009_REPORT.md}. The aligned-quotient estimate uses Sections 5.1--5.4 of \path{C115-review-013_REPORT.md}.